\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[scaled=.92]{helvet}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=24mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{18283C}
\definecolor{sea}{HTML}{006760}
\definecolor{muted}{HTML}{495D70}
\definecolor{wash}{HTML}{EFF7F5}
\usepackage[colorlinks=true,linkcolor=sea,urlcolor=sea,
  pdftitle={A uniform log-squared bound for powers of 3/2},
  pdfauthor={Mo Li},pdfsubject={Distance to the nearest integer}]{hyperref}
\newcommand{\labeltext}[1]{{\sffamily\bfseries\footnotesize\color{sea}#1}}
\newcommand{\hd}[2]{\par\medskip{\sffamily\bfseries\large\color{ink}\textcolor{sea}{#1}\quad #2\par}\smallskip}
\newcommand{\step}[1]{\textcolor{sea}{\sffamily\bfseries #1}\enspace}
\newcommand{\dist}[1]{\left\lVert #1\right\rVert}
\newcommand{\Z}{\mathbb Z}

\newcommand{\zz}{\mathbb Z[1/3]}
\newcommand{\finish}{\hfill$\square$}
\begin{document}
\color{ink}
{\sffamily\bfseries\fontsize{23}{27}\selectfont
A uniform log-squared bound\\for powers of $3/2$\par}
\vspace{4pt}
{\sffamily\textbf{Mo Li}\quad\textcolor{muted}{AI-generated manuscript by ChatGPT (OpenAI)}\par}
\vspace{6pt}

Write $\dist{x}=\min_{a\in\Z}|x-a|$ for the distance to the nearest integer. For a real
$\xi\in[1,3/2]$, call $n$ a \emph{hit} when the fractional part of $\xi(3/2)^n$ lies in
$[1/5,4/5]$. Both endpoints count.
\par\smallskip
\begingroup\setlength{\fboxsep}{10pt}\noindent
\colorbox{wash}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}
\step{Theorem} For every integer $N\ge 2$ and every $1\le\xi\le 3/2$,
\[
 H_N(\xi):=
 \#\left\{0\le n<N:\dist{\xi(3/2)^n}\ge\tfrac15\right\}
 \ \ge\ \frac{(\log_2 N)^2}{192}.
\]
\end{minipage}}\endgroup
\par\smallskip

The same constant works for every $\xi$ in the interval, even if a different
$\xi$ is chosen for each $N$. For example, when $N=2^{96}$ the bound
guarantees at least $48$ hits.

The argument counts hits in the disjoint intervals $[8^j,8^{j+1})$. If too few
occur, simultaneous approximation places their indices close to multiples of a common integer.
This gives a polynomial with small coefficients evaluated at a power of $2/3$.
A second pigeonhole argument then produces an integer which is divisible by
a power of two larger than its absolute value. The key to ruling out zero is that
the lowest nonzero term of each auxiliary polynomial controls both its ordinary
size and its divisibility by powers of two.

\hd{1}{An identity from rounding}
Put $x_n=\xi(3/2)^n$, $y_n=\lfloor x_n+1/2\rfloor$, $e_n=x_n-y_n$ and
\[
 b_n=2y_{n+1}-3y_n=3e_n-2e_{n+1}.
\]
Since $|e_n|\le1/2$, the integer $b_n$ has $|b_n|\le 2$. If neither $n$ nor $n+1$
is a hit, then $|b_n|<1$ and $b_n=0$. Also,
\[
 \tfrac12(3/2)^n\le y_n\le 2(3/2)^n .
 \tag{1}
\]
For any positive integer $m$, let $\ell=7m-1$ and $u=2/3$. Multiplying the
recurrence by $u^j$ and summing gives
\[
 3y_m+\sum_{j=0}^{\ell-1} b_{m+j}u^j
    =3u^\ell y_{m+\ell}.                                           \tag{2}
\]
Indeed, $b_{m+j}u^j=3(u^{j+1}y_{m+j+1}-u^j y_{m+j})$. The last index is $8m-1$, so both endpoints of every transition in (2)
belong to $[m,8m)$.

Every such interval contains at least one hit. Otherwise (2) would give
$2^\ell\mid y_m$ since $3$ is odd, while (1) gives
$0<y_m\le 2(3/2)^m<2^\ell$. We now prove a bound that grows with $m$.

\newpage
\hd{2}{Few hits would give a polynomial with small coefficients}
Let $h\ge12$ be an integer, $m=8^h$, and let $r$ count the hits in $[m,8m)$.
Our claim is
\[
                              8r>h-4 .                             \tag{3}
\]
A lower bound linear in $h$ will yield a quadratic bound in $\log_2 N$
when we sum over the intervals. Suppose instead that $8r\le h-4$. Write those hit indices as $m+a_i$, with
$0\le a_i<7m$ and $1\le i\le r$. Set $P=m/16$.

\step{Choosing an integer step}
Divide $[0,1)^r$ into $256^r$ equal cubes of side $1/256$.
Two of the $256^r+1$ vectors of fractional parts of
$(qa_1/P,\ldots,qa_r/P)$ for $0\le q\le256^r$ share a cube. Subtracting
the indices gives a positive integer $q$ such that
\[
 q\le256^r\le 2^{h-4},\qquad
 \left|a_i-s_iP/q\right|\le\frac{P/q}{256}
 \quad\text{with integers }s_i\ge0 .
\]
Set $R=P/q$, $L=\lceil R\rceil$ and $d=\lfloor L/128\rfloor$. We have
$4^h\le R\le L\le m/16$, since $P$ is integral. Moreover,
\[
 s_i\le 7m/R+1\le8\cdot 2^h\le L/512.
\]
If $0\le j<\ell$ and $b_{m+j}\ne0$, then $j$ is $a_i$ or $a_i-1$ for some
$i$. Consequently
\[
 |j-s_iL|\le1+R/256+s_i\le L/128.
\]
Since $j-s_iL$ is an integer, the distance is at most $d$.

\step{Grouping the terms}
For every such $j$ choose one nonnegative integer $s(j)$ satisfying
$|j-Ls(j)|\le d$. Define
\[
 V=u^L,\qquad Y=3\cdot6^d y_m,\qquad
 G(T)=\sum_{\substack{0\le j<\ell\\b_{m+j}\ne0}}
          b_{m+j}\,6^d u^{j-Ls(j)}T^{s(j)} .
\]
For $|a|\le d$ the number $6^d u^a=2^{d+a}3^{d-a}$ is an integer of
size at most $9^d$. Hence $G\in\Z[T]$. With $G_i$ denoting its coefficients,
put $M=1+\sum_i|G_i|$. Then
\[
 M\le1+2\ell\,9^d,\qquad
 \log_2(3M)\le3h+6+4d\le\frac{3L}{64}.                           \tag{4}
\]
Indeed, $3M\le 42m\,9^d<2^{3h+6+4d}$. For the last step, use
$3h+6\le4^h/64$ for $h\ge12$ by induction, and $4d\le L/32$. Multiplying
(2) by $6^d$ now gives the exact identity
\[
                  Y+G(V)=3\cdot6^d u^\ell y_{m+\ell}.              \tag{5}
\]

\newpage
\hd{3}{Two short polynomials and a large divisor}
At $V=(2/3)^L$, each factor of $T$ supplies $L$ factors of two in the numerator.
We will cancel the first $k$ coefficients of $A+BG$ while keeping the degrees
of $A$ and $B$ close to $k/2$. This keeps the cost of clearing denominators low.
Write
\[
 k=\lfloor\ell/L\rfloor,\qquad s=\lfloor 11k/20\rfloor,\qquad
 D=2^{\lfloor L/2\rfloor}.
\]
There are integer polynomials $A,B$, each of degree at most $s$, not both zero,
with every coefficient of absolute value at most $D$, such that
\[
                       A(T)+B(T)G(T)\equiv0\pmod{T^k}.             \tag{6}
\]
Indeed, start with all pairs of polynomials of degree at most $s$ with
coefficients in $\{0,\ldots,D\}$. Each of the first $k$ coefficients of
$A+BG$ lies between $-DM$ and $DM$. By (4),
\[
   3M<(D+1)^{1/10},\qquad
   (2DM+1)^k\le (3DM)^k<(D+1)^{11k/10}<(D+1)^{2(s+1)} .
\]
Here $3L/64<\lfloor L/2\rfloor/10$ since $L\ge4^{12}$.
Two inputs have the same first $k$ output coefficients. Subtract them to obtain (6).

\step{Divisibility}
Consider the integer
\[
                  W=3^{sL}\big(A(V)-YB(V)\big).
\]
Work in $\zz$, the rationals with denominator a power of three.
By (6), $A(V)+B(V)G(V)$ is a multiple of $2^{kL}$ in this ring.
By (5), so is $B(V)(Y+G(V))$, since $\ell\ge kL$. Subtracting gives
$2^{kL}\mid W$ in $\Z$, as powers of three are odd.

\step{Size}
The elementary inequalities $(3/2)^{12}>2^7$ and $(3/2)^5<2^3$ give
\[
                    \tfrac7{12}<\log_2(3/2)<\tfrac35.             \tag{7}
\]
Since $V<1/2$, both $|A(V)|$ and $|B(V)|$ are at most $2D$.
By (1), $1+Y\le7\cdot6^d(3/2)^m$. Thus
\[
 \begin{aligned}
 |W|&\le 3^{sL}\,2D(1+Y)\\
    &\le 2^{(22/25)kL+(3/5)m+L}<2^{kL}.
 \end{aligned}\tag{8}
\]
For the second inequality, use $s\le11k/20$, $\log_2 3<8/5$, and
$4+L/2+3d<L$. For the strict inequality, $kL>\ell-L>6m$ and
$L\le m/16$ give $(3/5)m+L<(3/25)kL$.
Divisibility and (8) force
\[
                              A(V)=YB(V).                         \tag{9}
\]

\newpage
\hd{4}{Why equality is impossible}
Let $C(T)=\sum_i c_i T^i$ be any nonzero integer polynomial with
$|c_i|\le D$. Write $a$ for its least index with $c_a\ne0$.
For a nonzero rational number $z$, let $v_2(z)$ be the exponent of two in
its numerator minus that in its denominator.

The first nonzero term of $C(V)$ has exponent $La+v_2(c_a)$, strictly below
$L(a+1)$ since $|c_a|\le D<2^L$. Every later term is divisible by $2^{L(a+1)}$
in $\zz$. Hence $C(V)\ne0$ and
\[
                 \left\lfloor v_2(C(V))/L\right\rfloor=a.         \tag{10}
\]
The same first term also controls ordinary size. By (7),
$DV<2^{-L/12}$, so the sum of the absolute values of the terms after $c_a$
in $V^{-a}C(V)$ is at most $DV/(1-V)<1/2$. Thus
\[
                  \tfrac12 V^a\le |C(V)|\le 2D V^a .             \tag{11}
\]
In (9), neither polynomial can be zero, since they are not both zero and
$Y>0$. Let $a,b$ be their respective least nonzero indices. Since $Y$
is an integer, (9) and (10) give $a\ge b$. Equation (11) now gives
\[
 Y=|A(V)/B(V)|\le 4D V^{a-b}\le4D .
\]
Yet $Y\ge(3/2)^m>2^{7m/12}>4D$ by (1), (7) and $L\le m/16$.
This contradiction proves (3).

\hd{5}{Counting disjoint intervals}
Put $J=\lfloor\log_8 N\rfloor$. The $J$ full intervals $[8^h,8^{h+1})$,
$0\le h<J$, each contribute at least one hit by Section 1.
When $J\ge12$, the integer inequality (3) gives $r\ge(h-3)/8$, so
\[
 H_N(\xi)\ge 12+\sum_{h=12}^{J-1}\frac{h-3}{8}
     =\frac{J^2-7J+132}{16}\ge\frac{9(J+1)^2}{192}.
\]
The last inequality reduces to $(J-17)^2+236\ge0$.
For $1\le J<12$, $J\ge9(J+1)^2/192$ suffices. If $J=0$ and $N\ge2$,
at least one of $0,1$ is a hit, since otherwise $y_0=1$ and $2y_1=3$.
In all cases $\log_2 N<3(J+1)$, proving the theorem.\finish

\vfill
{\small
\step{Context}
Xiang Gao and Chi Hoi Yip,
\href{https://arxiv.org/abs/2408.02972v3}{\emph{On the fractional parts of certain sequences of $\xi\alpha^n$}},
Theorem 1.2, give a logarithmic lower bound in a more general setting.
The argument here is self-contained. It makes no claim of priority or of
equidistribution.\par
\step{Contributions} Mo Li initiated and sponsored this investigation. ChatGPT (OpenAI) produced the mathematical argument and manuscript.\par}
\end{document}